\documentclass[10pt,twocolumn]{article}
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage[T1]{fontenc}
\pdfmapfile{+lm.map}
\pdfmapfile{+symbols.map}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,array,graphicx,microtype}
\usepackage{xcolor}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!40!black,citecolor=blue!40!black,urlcolor=blue!40!black]{hyperref}
\usepackage{cleveref}
\newtheorem{theorem}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}

\DeclareMathOperator{\Tr}{Tr}

\DeclareMathOperator{\Sym}{Sym}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\D}{\mathcal D}
\newcommand{\LL}{\mathcal L}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}

\newcommand{\rh}{\rho_{\lambda,\beta}}
\newcommand{\PatchCount}{77}
\newcommand{\RouteChecks}{13,398}
\newcommand{\FormalCount}{22}

\hypersetup{pdftitle={Connected feasibility and covariance boundaries in pair-local Gibbs preparation},pdfauthor={Mark Gladden}}
\title{Connected feasibility and covariance boundaries\\in pair-local Gibbs preparation}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{9 November 2026}
\begin{document}
\twocolumn[{\maketitle
\begin{abstract}
We determine a connected region of exact Gibbs-state preparation for a five-spin Ising family with a $ZZ$ perturbation. Each quantum jump must be supported on one adjacent pair, while coherent control is unrestricted. Exact-arithmetic certificates give primitive stationary controllers for every coupling in $[-2.6\times10^{-8},5\times10^{-8}]$ at inverse temperature four, with a nonzero certified temperature width. This joins previously isolated feasible boxes to the component containing the unperturbed target. Separately, the augmented population map has full row rank throughout $|\lambda|\le10^{-7}$, and all energy gaps exceed $0.079$. Symmetry averaging makes a 128-dimensional real covariance formulation equivalent to the full complex local-noise feasibility problem. Combined with strict outer obstructions, these results place both endpoints of the zero-containing feasible component in explicit brackets and show that every boundary controller lies on a common proper covariance face. Population-map rank loss and energy-level collision are therefore excluded as boundary mechanisms in this region. The proof uses polynomial target enclosures, actual-equation correction, Bernstein positivity, and finite-dimensional convexity. The result is specific to this finite system; it gives no unique global transition, mixing rate, or practical tolerance.
\end{abstract}\vspace{0.6em}}]

\section{Introduction}
Can a prescribed interacting Gibbs state be prepared by strictly local noise if one is free to engineer the coherent Hamiltonian? The spectral stabilizability criterion reduces this question to cancellation of dissipative population drift. That reduction is useful only if positivity, locality, and the actual Gibbs coefficients are controlled. In particular, a failed continuation formula is not an impossibility theorem, and isolated feasible points do not establish a connected feasible region.

We study a five-spin Ising family with an adjacent $ZZ$ perturbation. Earlier certificates for this family gave a connected interval around zero, two much farther positive boxes, and nearby negative boxes. Their unresolved connection left open whether the outer boxes belonged to the component containing zero. We close that gap by certifying the entire connecting interval. A separate rank certificate and a complete symmetry reduction then identify a covariance-face obstruction at the endpoints of that component. This is structural information beyond locating another feasible or infeasible point.

The underlying methods have substantial precedent. Sauer, Gneiting, and Buchleitner~\cite{SGB2013} gave coherent reconstruction and Hamiltonian-independent stabilizability conditions. Linowski, Rudnicki, and Gneiting~\cite{LRG2023} developed the spectral criterion, including degenerate eigenspaces. Local-Lindblad semidefinite feasibility and dual obstructions appear in Refs.~\cite{TDKP2023,SKPT2026}. Symmetry reduction of semidefinite programs~\cite{GP2004}, facial reduction~\cite{BW1981}, and verified semidefinite feasibility~\cite{KNZ2025} are established methods. We do not claim these general tools as new.

Noncommuting Gibbs stabilization also predates this example. Johnson, Ticozzi, and Viola~\cite{JTV2016} study frustration-free quasi-local stabilization and report five- and six-spin Ising examples with four-body Liouvillian neighborhoods. Arad, Firanko, and Gurevich~\cite{AFG2025} construct local channels and derive effective Gibbs Hamiltonians from their faithful fixed points. A channel $\mathcal E$ also gives a Lindblad generator $\mathcal E-\mathrm{id}$, so continuous time is not a distinction from that work. Here the target Hamiltonian is prescribed, each jump has strict pair support, and coherent control is separately unrestricted. Exact quasi-local Gibbs samplers~\cite{CKG2025,CKBG2025,DLL2025} have different support guarantees: rapidly decaying tails need not vanish outside one adjacent pair.

Our contribution is the verified connected component information and covariance-face mechanism for this specified target and resource class. The coupling scale and covariance margins remain extremely small. These facts limit practical relevance and do not support a thermodynamic-limit or first-general-construction claim.

\section{Target and resource class}\label{sec:model}
On $(\C^2)^{\otimes5}$, define
\begin{equation}\label{eq:model}
\begin{aligned}
H_\lambda&=\sum_{j=1}^{5}Z_j+\sum_{j=1}^{4}X_jX_{j+1}+\lambda V,\\
V&=\sum_{j=1}^{4}Z_jZ_{j+1},\qquad
\rh=\frac{e^{-\beta H_\lambda}}{\Tr e^{-\beta H_\lambda}}.
\end{aligned}
\end{equation}
The allowed generator is
\begin{equation}\label{eq:generator}
\begin{aligned}
\LL(\rho)&=-i[K,\rho]+\sum_\alpha\D_{L_\alpha}(\rho),\\
\D_L(\rho)&=L\rho L^\dagger-\tfrac12\{L^\dagger L,\rho\}.
\end{aligned}
\end{equation}
Here $K$ is any Hermitian $32\times32$ matrix, while each $L_\alpha$ is individually supported on one adjacent pair. Single-site jumps are included. A coherent sum of operators on different pairs is generally not an allowed individual jump.

Center each jump by subtracting $(\Tr L_\alpha)I/32$. The scalar contribution is absorbed into the unrestricted coherent control and does not enlarge jump support. With centered jumps, define
\begin{equation}
S=\frac1{32}\sum_\alpha\norm{L_\alpha}_F^2.
\end{equation}
An unsubscripted matrix norm denotes the operator norm. The Frobenius norm here is unnormalized. Feasibility will mean stationarity with $S=1$. The obstructions also apply to every $S>0$ by homogeneity; purely coherent evolution with $S=0$ is not excluded.

Use the 15 nonidentity two-site words in the real orthogonal gauge $I,X,-iY,Z$. Their normalized Hilbert--Schmidt products are $\Tr F_a^\dagger F_b/32=\delta_{ab}$. Four Hermitian PSD coefficient matrices represent the allowed noise. We adopt
\begin{equation}\label{eq:covariance}
\D_C(\rho)=\sum_{p,a,b}(C_p)_{ab}
\left(F_{p,b}\rho F_{p,a}^\dagger-\tfrac12\{F_{p,a}^\dagger F_{p,b},\rho\}\right).
\end{equation}
For $L=\sum_b c_bF_{p,b}$, the corresponding covariance is $\bar c c^{\mathsf T}$; thus $C_p\succeq0$ and $S=\sum_p\Tr C_p$. Conversely, factoring a covariance gives local jumps. An onsite jump is assigned to one supporting pair, not counted twice. Such assignments are nonunique, but the normalized covariance set is compact.

\subsection{A feasibility-complete symmetry reduction}\label{sec:symmetry}
The Hamiltonian is real symmetric and commutes with global parity $P=Z_1\cdots Z_5$ and spatial reflection $J$. Its spectrum is simple in the region studied below. Every spectral projector is therefore real and separately invariant under $P$ and $J$.

\begin{proposition}\label{prop:complete}
At finite $\beta\ne0$ and simple spectrum, full complex pair-noise feasibility is equivalent to feasibility in
\begin{equation}\label{eq:cone}
\mathcal K=\Sym_7^+\oplus\Sym_8^+\oplus\Sym_7^+\oplus\Sym_8^+.
\end{equation}
The four blocks are real prototype covariances on pairs $(1,2)$ and $(2,3)$, separated by parity. Each prototype is split equally between its location and its reflection. There are 128 upper-triangle coordinates.
\end{proposition}
\begin{proof}
Complex conjugation in the real word basis preserves PSD, trace, and every energy-population response: it conjugates the dissipative velocity and its real spectral diagonal is unchanged. Averaging makes the covariance real. Parity conjugation multiplies a word by $(-1)^{n_X+n_{-iY}}$; averaging kills the off-parity blocks, leaving dimensions seven and eight. Reflection exchanges the two pairs within each of the outer and inner orbits and reverses the order of the local word factors. Averaging identifies the two covariances on each orbit after this orthogonal permutation. Trace and populations are preserved at every step.

The averages are mixtures of generators, implemented by concatenating rescaled local jump lists, never by coherently adding jumps across different pairs. Their zero populations permit a global Hermitian coherent correction because the Gibbs populations are distinct. The reverse direction is immediate from local covariance factorization. Full details, including the conjugate coherent-control sign, appear in the supplement.
\end{proof}
Thus the real prototype family is complete for stationary feasibility, not just a construction ansatz. This conclusion uses unrestricted global coherent control. It does not preserve every property of a particular controller, a restricted coherent ansatz, or primitivity of an arbitrary symmetrized generator.

Let $x\in\R^{128}$ encode the blocks in \eqref{eq:cone}. The actual augmented map $A(\lambda,\beta)$ has the first 31 energy-population responses as rows and total covariance trace as its last row. Put $b=(0,\ldots,0,1)^{\mathsf T}$. Trace preservation supplies the omitted population equation. Feasibility is exactly
\begin{equation}\label{eq:feasible}
A(\lambda,\beta)x=b,\qquad C_j(x)\succeq0\quad(j=1,\ldots,4).
\end{equation}
In the real energy basis, an upper-triangle coordinate $(a,b)$ contributes
\begin{equation}\label{eq:A}
(2-\delta_{ab})\sum_j\left[(F_a)_{ij}(F_b)_{ij}p_j
-(F_a)_{ji}(F_b)_{ji}p_i\right]
\end{equation}
to population $i$. The final row is one on diagonal covariance coordinates and zero on off-diagonal coordinates.

\section{Connected feasibility and boundary structure}\label{sec:results}
Define
\begin{equation}
\begin{aligned}
I&=[-2.6\times10^{-8},\,5\times10^{-8}],\\
B&=[4-10^{-50},\,4+10^{-50}],\\
J_0&=[-10^{-7},\,10^{-7}].
\end{aligned}
\end{equation}

\begin{theorem}[Connected primitive realization]\label{thm:route}
Every $(\lambda,\beta)\in I\times B$ has an admissible stationary realization with $S=1$, 60 centered pair-supported jumps, and each physical pair covariance strictly above $10^{-33}I_{15}$. The implemented Hamiltonian can be chosen as $K=H_\lambda+K_c$ with $\norm K<3200$. The Gibbs state is unique and globally attractive on the full spin space. The covariance matrices, jumps, and coherent controls can be chosen continuously on this rectangle.
\end{theorem}

\begin{theorem}[Regular population map]\label{thm:rank}
Throughout $J_0\times B$, every consecutive energy gap is greater than $0.079$ and $A(\lambda,\beta)$ has row rank 32. A continuous right inverse exists with induced infinity norm below $6\times10^8$ in the fixed coordinates of \eqref{eq:A}.
\end{theorem}
The right-inverse bound is coordinate dependent. It is not a noise margin or a mixing-rate estimate.

The following inherited endpoint certificates are used without strengthening their constants. Set $r=10^{-40}$ and $\mathcal B(c)=\{|\lambda-c|\le r,\ |\beta-4|\le r\}$. At $a_-=-2.6\times10^{-8}$ and $a_+=5\times10^{-8}$, each point of $\mathcal B(a_\pm)$ has a primitive unit-activity realization with physical covariance above $10^{-27}I$ and $\norm K<3200$. At $b_-=-3\times10^{-8}$ and $b_+=6\times10^{-8}$, every admissible generator satisfies
\begin{equation}\label{eq:negative}
\norm{\LL(\rh)}_F\ge10^{-29}S
\quad\text{on }\mathcal B(b_\pm).
\end{equation}
These are full complex-noise, all-global-control obstructions. The current package freshly replays their exact rational tests; the supplement gives the witness and transport argument.

\begin{theorem}[Endpoints of the zero-containing component]\label{thm:boundary}
At $\beta=4$, let $\mathcal F\subseteq J_0$ be normalized stationary feasibility in the full resource class. Its connected component containing zero is a compact interval $[\tau_-,\tau_+]$, with
\begin{equation}\label{eq:brackets}
\begin{aligned}
-3\times10^{-8}&<\tau_-<-2.6\times10^{-8},\\
5\times10^{-8}&<\tau_+<6\times10^{-8}.
\end{aligned}
\end{equation}
At either endpoint, the set of feasible prototype covariances has a nonzero common kernel in at least one fixed parity block. Hence all feasible covariances lie in a common proper face of \eqref{eq:cone}. For every original complex covariance representation, the corresponding reflected physical-pair orbit has singular covariance matrices.
\end{theorem}
The two possible pair orbits are $\{(1,2),(4,5)\}$ and $\{(2,3),(3,4)\}$. The theorem does not identify which orbit or how many kernel directions occur at either unknown endpoint. It does not force all four pair covariances to be singular, imply loss of primitivity, or assert a closing Lindblad gap. Other disconnected feasible components may exist outside $[\tau_-,\tau_+]$. The same argument applies separately to each fixed $\beta\in B$, without claiming continuity of the endpoints as functions of temperature.

\begin{figure*}[t]
\centering\includegraphics[width=.96\textwidth]{figures/connected_feasibility.pdf}
\caption{At $\beta=4$, the whole green interval is certified primitive feasible. The two shaded brackets contain the endpoints of the feasible component containing zero. Crosses mark all-controller infeasible boxes, whose $10^{-40}$ radii are below graphical resolution. The global rank and energy-gap certificates cover a larger interval. The bracket interiors and any other feasible components remain unclassified.}\label{fig:route}
\end{figure*}

\section{Exact continuation certificates}\label{sec:certificate}
The proof separates the target enclosure from covariance conditioning. Numerical discovery supplies candidate rational coefficients, but no optimizer status or sampled eigenvalue is used for acceptance.

\subsection{One global target enclosure}
Put $t=\lambda/10^{-7}$. Rational degree-ten polynomials approximate all 32 eigenvectors, energies, and normalized Gibbs populations at $\beta=4$. Their common coefficient denominator is $D=10^{110}$. The verifier expands the entire eigenvector residual and normalization defect, including terms beyond degree ten. The resulting bounds are
\begin{equation}\label{eq:globalerrors}
\begin{aligned}
\|\widehat U-U\|_2&<2.357\times10^{-69},\\
\|\widehat p-p\|_1&<8.056\times10^{-65},\\
\max_{i,k}|\widehat A_{ik}-A_{ik}|&<8.057\times10^{-62}.
\end{aligned}
\end{equation}
They hold uniformly for $|t|\le1$, not only at interpolation nodes. A normalized matrix-exponential Taylor enclosure anchors the populations at zero. Polynomial exponential differential residuals and normalization residuals then control them over the segment. No commutation assumption between $H_0$ and $V$ is made.

The map polynomial is reconstructed from the literal Pauli matrices using \eqref{eq:A}. Discarded high-degree terms and all rounded products are bounded separately. Its saved coefficients must agree exactly with that reconstruction. Changing temperature adds at most $80|\beta-4|$ per map entry, because the eigenprojectors are fixed at each $\lambda$ and $\|\partial_\beta\rho\|_1<20$.

\subsection{Rank without covariance weighting}
A single pair of rational matrices $N_0\in\R^{32\times32}$ and $R_0\in\R^{128\times32}$ gives
\begin{equation}\label{eq:rankcert}
\norm{N_0A R_0-I}_\infty<0.006861<0.01
\end{equation}
uniformly on $J_0\times B$. The exact polynomial row-sum bound is below $0.006860754$; target uncertainty contributes less than $5.51\times10^{-38}$. Also
\begin{equation}
\norm{N_0}_\infty<1.351\times10^8,
\qquad\norm{R_0}_\infty<3.985.
\end{equation}
Neumann inversion proves the rank claim. Since $N_0 A R_0$ is invertible, so is square $N_0$, and
\begin{equation}
R_0(N_0AR_0)^{-1}N_0
\end{equation}
is a right inverse of $A$. The stated $6\times10^8$ bound follows. This certificate is independent of positivity or the very large covariance-weighted preconditioners used below.

\subsection{Covariance predictors and actual equations}
The route uses \PatchCount{} rational closed subintervals with exactly checked adjoining endpoints. On a patch, write $\lambda=c+hs$, $|s|\le1$. Let $\widehat x(s)$ be a rational quadratic covariance predictor, with fixed rational $N,R,T_j$. Define
\begin{equation}\label{eq:correct}
\begin{aligned}
M(s)&=N A(\lambda,\beta)R,\\
f(s)&=N[b-A(\lambda,\beta)\widehat x(s)],\\
y(s)&=M(s)^{-1}f(s),\qquad x(s)=\widehat x(s)+Ry(s).
\end{aligned}
\end{equation}
These are definitions using the actual Gibbs map. Invertibility of $M$ implies invertibility of $N$ and hence $Ax=b$ exactly. Neither the predictor nor a rounded eigenbasis is declared stationary.

The verifier translates the global map polynomial to the patch and forms polynomial approximants $\widehat M,\widehat f$. Rational degree-20 inverse and solution predictors $J,\widehat y$ are generated by fixed recurrences. All coefficients of $J\widehat M-I$ and $\widehat M\widehat y-\widehat f$ are checked, including their full high-degree tails. With model-error bounds $e_M,e_f$, set
\begin{equation}\label{eq:predictor}
\begin{aligned}
\theta&=\|J\widehat M-I\|_*+\|J\|_*e_M,\\
\mu&=\|J\|_* /(1-\theta),\\
e_y&=\mu\bigl(\|\widehat M\widehat y-\widehat f\|_*
+e_M\|\widehat y\|_*+e_f\bigr).
\end{aligned}
\end{equation}
Here $\|\sum Q_ns^n\|_*:=\sum_n\|Q_n\|_\infty$, with the vector counterpart for right-hand sides. Acceptance requires $\theta<1/4$. A Neumann argument gives actual invertibility and $\|y-\widehat y\|_\infty\le e_y$.

For each block, form the exact polynomial
\begin{equation}
W_j(s)=T_j C_j(\widehat x(s)+R\widehat y(s))T_j^{\mathsf T}.
\end{equation}
On each half of the patch, convert its degree-20 monomials into Bernstein coefficients. Every one of the $2\cdot21\cdot4=168$ matrix coefficients is proved strictly above $10^{-4}I$ by exact fraction-free elimination and positive leading principal minors. Bernstein weights are nonnegative and sum to one. If $G$ bounds the transformed correction map and $\mathcal T=\max_j\|T_j\|_\infty\|T_j^{\mathsf T}\|_\infty$, acceptance requires
\begin{equation}\label{eq:floor}
G e_y<\tfrac12\,10^{-4},\qquad
\frac{10^{-4}-Ge_y}{2\mathcal T}>10^{-33}.
\end{equation}
The factor two is the physical reflection split. This proves strict positivity for every point of each patch, with all target and rounding errors included. Exact endpoint matching covers all of $I$ without an uncertified gap.

\subsection{Continuous controller families}
A positive feasible covariance at a full-row-rank parameter extends to a positive continuous local solution by \eqref{eq:correct}. Each local neighborhood is shrunk until every physical covariance remains strictly above $10^{-33}I$, using the strict margin at its center and continuity. The certified rectangle is compact, so a finite open cover of such solutions exists. A continuous partition of unity gives a convex mixture at each parameter. Linearity of $A$ preserves $Ax=b$, and convexity preserves the strict covariance floor. The positive square root of each physical covariance gives 15 continuous local jumps per pair without eigenvector-gauge choices. The coherent reconstruction below is continuous in spectral projectors. This establishes the continuity assertion of Theorem~\ref{thm:route}; touching closed patch endpoints alone are not being mistaken for identical controls.

\section{Why the endpoints are covariance faces}\label{sec:face}
Fix $\beta=4$. The normalized full covariance set is compact. The zero-population condition is closed and continuous in $\lambda$ because the target spectrum remains simple. Its projection $\mathcal F\subseteq J_0$ is therefore compact. By Theorem~\ref{thm:route}, the component containing zero contains $I$. A connected subset of the real line is an interval, and a component of a compact set is closed. The strict outer negative boxes bound this component on both sides. Strict positivity at the ends of $I$, together with full row rank, extends feasibility locally beyond them. This proves the strict brackets \eqref{eq:brackets} for the component endpoints, rather than for unspecified remote feasible points.

For the face conclusion, let $t_*$ be an interior boundary point of $\mathcal F$. If $A(t_*)x_*=b$ with all four prototype blocks positive definite, choose a right inverse $R_*$ of $A(t_*)$. Near $t_*$,
\begin{equation}\label{eq:regular}
x(t)=x_*+R_*[A(t)R_*]^{-1}[b-A(t)x_*]
\end{equation}
is continuous, feasible, and remains strictly positive. This contradicts the boundary property. Thus no boundary feasible tuple lies in the interior of the product PSD cone. This argument uses rank of the augmented map, which Theorem~\ref{thm:rank} certifies independently.

There is a common face, not just a singular block that may vary without a shared direction. For block $j$, let
\begin{equation}
E_j=\bigcap_{x\text{ feasible at }t_*}\ker C_j(x).
\end{equation}
Suppose every $E_j$ were zero. In a finite-dimensional space, each zero intersection is already the intersection of finitely many of these kernels: successively choose a matrix that decreases the current intersection dimension. Take the union of these finite selections over the four blocks and average their feasible tuples. For PSD matrices, the kernel of a positive weighted sum is the intersection of the kernels. Every block of this average is then positive definite, a contradiction. Hence some fixed $E_j$ is nonzero, exposing a proper covariance face shared by all feasible tuples. This is the concrete geometry of failure of strict feasibility, within standard facial-reduction theory~\cite{BW1981}.

Finally choose a nonzero real, definite-parity $v\in E_j$. The corresponding symmetrized physical quadratic form is an average of nonnegative forms from an original covariance, its conjugate, parity transform, and reflected partner. Its value at $v$ is zero. Every summand must be zero, and for a Hermitian PSD matrix $C$, $v^\dagger Cv=0$ implies $Cv=0$. Thus every original covariance has the corresponding kernel direction on the fixed reflected pair orbit. Reflection reverses the local word order; the kernel vector on the partner pair is transformed accordingly. The argument applies to every allowed covariance representation, although pairwise ranks themselves depend on how onsite jumps are assigned.

The theorem concerns the cone of local noise coefficients. Singular covariance need not destroy the algebra generated by the surviving jumps. It therefore does not identify loss of primitivity or a dynamical critical exponent. The energy gap and population-map rank remain regular, and the canonical coherent control remains bounded even at a semidefinite feasible endpoint.

\section{Coherent control and full-spin attraction}\label{sec:control}
For distinct Gibbs populations $p_i$, zero dissipative populations imply exact cancellation with
\begin{equation}\label{eq:K}
(K_c)_{ij}=\frac{i\D_C(\rho)_{ij}}{p_i-p_j}\quad(i\ne j),
\qquad (K_c)_{ii}=0.
\end{equation}
Hermiticity follows directly, and $-i[K_c,\rho]+\D_C(\rho)=0$. This is the established spectral construction~\cite{SGB2013,LRG2023}, not a new stabilizability criterion. Adding $H_\lambda$ does not change stationarity.

For completeness, write $R_D=\sum L_\alpha^\dagger L_\alpha$ and $B_D=\sum L_\alpha\rho L_\alpha^\dagger$. Unit activity and the 15-word local basis give $\|R_D\|\le15$. Zero populations give $(B_D)_{ii}=p_i(R_D)_{ii}$. PSD Cauchy--Schwarz therefore bounds
\begin{equation}
|\D_C(\rho)_{ij}|\le
\left(\sqrt{p_ip_j}+\frac{p_i+p_j}{2}\right)
\sqrt{(R_D)_{ii}(R_D)_{jj}}.
\end{equation}
The ratio with $|p_i-p_j|$ is at most $(15/2)\coth(\beta g/4)$, where $g>0.079$. Since $\beta>3.99$, $\|H_\lambda\|<10$, and $\coth u\le1+1/u$,
\begin{equation}\label{eq:Kn}
\|H_\lambda+K_c\|
<10+31\frac{15}{2}\left(1+\frac4{3.99\cdot0.079}\right)<3200.
\end{equation}
This bound also holds for semidefinite feasible covariance and precludes an obligatory control blow-up at the identified endpoints.

Strict positive pair covariances make the jump span contain all onsite $X_j,Z_j$. The Gibbs state is faithful. Pairing the Lindblad dissipation identity
\begin{equation}
\LL^*(A^\dagger A)-\LL^*(A^\dagger)A-A^\dagger\LL^*(A)
=\sum_\alpha[L_\alpha,A]^\dagger[L_\alpha,A]
\end{equation}
with that state shows that a peripheral Heisenberg eigenoperator must commute with every jump. The onsite Pauli commutant is scalar. Boundedness of a finite-dimensional completely positive unital semigroup excludes nontrivial peripheral Jordan blocks. Duality gives uniqueness and convergence from every density matrix. The faithful-state commutant criterion for uniqueness is also given in Ref.~\cite[Theorem 4]{CHL2024}; convergence here follows from the peripheral-eigenoperator argument just supplied. No Gaussian-sector restriction or rate estimate is used.

The target is Gibbs for $H_\lambda$, while the implemented Hamiltonian is $H_\lambda+K_c$. The result is controlled preparation of a prescribed Gibbs density matrix, not passive equilibration to the Gibbs state of the implemented Hamiltonian.

\section{Verification and scope}\label{sec:scope}
The fresh acceptance program reconstructs the global map from literal spectral inputs, verifies the global rank certificate, checks every continuation patch, and verifies exact coverage. It does not trust saved success flags or saved error bounds. The route contains \PatchCount{} accepted patches and \RouteChecks{} exact checks, including 168 Bernstein tests per patch. The inherited four-box verifier freshly completes its 96 checks. Separate high-precision full-spin diagnostics and deliberate invalid-certificate tests are recorded in the reproduction supplement. Floating residuals are diagnostics; stationarity is an identity for the actual corrected coefficients.

A separate Lean supplement proves \FormalCount{} scoped declarations in one source module. Its substantive bridges include exact affine correction, feasible convex mixtures, PSD quadratic-form radical and weighted-kernel results, and symmetry/continuity statements with explicit hypotheses. The source inventory states each theorem's assumptions and relation to the analytic argument. The physical Pauli map, transcendental target enclosure, complete certificate execution, and semigroup-attraction argument are not joined into a kernel-checked physical theorem. Exact Python arithmetic, analytic proofs, and scoped Lean results are complementary forms of evidence, not interchangeable claims of formal verification.

Several questions remain. The exact component endpoints, their exposing vectors and face dimensions are unknown. The entire intervals between the primitive route and the negative centers are not classified. Other feasible components, boundary primitivity, and mixing rates remain open. There is no claim that every smaller absolute coupling is feasible beyond the component statement, or that all four covariance blocks vanish together. The $10^{-50}$ temperature width and $10^{-33}$ covariance floor are conservative certification constants, not meaningful experimental tolerances. A full interacting construction with coherent support restricted to four sites remains a separate problem.

\section{Research contributions and availability}
Mark Gladden directed this research at EQP AI, including scope and supervision of development, criticism, formalization, and manuscript preparation. OpenAI models contributed mathematical derivations, software, proof drafts, formalization, literature comparison, criticism, and writing. Separate AI-assisted reviews are internal checks, not independent external mathematical review. The contribution claimed here is the concrete connected-feasibility and regular-map covariance-boundary result, not the general optimization or symmetry tools.

The accompanying technical supplement and compact reproduction archive contain editable sources, literal rational certificates, acceptance programs, scoped Lean sources, and review records. Original research archives are preserved unchanged. No public deposit or external peer review is asserted.

\bibliographystyle{plainnat}
\bibliography{references}
\end{document}


\maketitle
\begin{abstract}
This supplement specifies the exact target enclosure, polynomial continuation tests, inherited endpoint witnesses, and scoped formal interfaces supporting the main manuscript. The scientific claim is a connected primitive-feasible rectangle and regular population map for the stated five-spin family, with common covariance-face constraints at the component boundaries. Every numerical comparison used for acceptance is rational. Analytic arguments link those inequalities to the actual Gibbs state. Separate high-precision diagnostics and Lean proofs have explicitly narrower roles.
\end{abstract}
\tableofcontents

\section{Literal physical map and covariance conventions}\label{sec:literal}
Let $H_\lambda=\sum_{j=1}^5Z_j+\sum_{j=1}^4X_jX_{j+1}+\lambda\sum_{j=1}^4Z_jZ_{j+1}$ on dimension 32, and $\rho_{\lambda,\beta}=e^{-\beta H_\lambda}/\Tr e^{-\beta H_\lambda}$. The real single-site basis is
\[
I=\begin{pmatrix}1&0\\0&1\end{pmatrix},\quad
X=\begin{pmatrix}0&1\\1&0\end{pmatrix},\quad
-iY=\begin{pmatrix}0&-1\\1&0\end{pmatrix},\quad
Z=\begin{pmatrix}1&0\\0&-1\end{pmatrix}.
\]
All embedded words are real signed permutation matrices. Their adjoint is their transpose, even when a word is anti-Hermitian. This real gauge is a diagonal unitary phase change from the physical Hermitian Pauli basis.

On each of prototype pairs $(1,2)$ and $(2,3)$, list two-site words lexicographically in the order $I,X,-iY,Z$, omit $II$, and separate them by the parity of the number of $X$ or $-iY$ factors. The blocks have sizes $7,8,7,8$. Upper-triangle entries $(j,a,b)$ with $a\le b$ are actual symmetric matrix entries, not $\sqrt2$-normalized coordinates. Thus there are $2(28+36)=128$ coordinates, and an off-diagonal coordinate contributes both covariance entries. Each prototype dissipator is divided equally between its location and spatial reflection.

For actual real ordered eigenvectors $u_i$ and populations $p_i$, the first 31 rows of $A$ are
\[
A_{i,(j,a,b)}=(2-\delta_{ab})\sum_k\left[
(u_i^{\mathsf T}F_a u_k)(u_i^{\mathsf T}F_b u_k)p_k
-(u_k^{\mathsf T}F_a u_i)(u_k^{\mathsf T}F_b u_i)p_i\right].
\]
The last row is $1$ on diagonal covariance entries and $0$ otherwise. Column signs of the eigenvectors cancel. Each coordinate dissipator preserves trace, so omission of one population equation is exact. The reflection equality of population responses follows from invariance of each simple spectral projector, not from a numerically selected eigenvector parity.

With the main manuscript's covariance convention,
\[
\D_C(\rho)=\sum_{p,a,b}(C_p)_{ab}
(F_{p,b}\rho F_{p,a}^\dagger-\tfrac12\{F_{p,a}^\dagger F_{p,b},\rho\}),
\]
a jump coefficient vector $c$ gives $C=\bar c c^{\mathsf T}$. In the real symmetric subfamily this equals the familiar real factorization convention. For complex covariances, the order of indices must be retained when comparing the dual quadratic form. The direct real-basis helper stores twice the dissipator cross-response; its anticommutator contains $F_b^{\mathsf T}F_a$, and the off-diagonal symmetric coordinate adds the exchanged response.

\section{Completeness of symmetry reduction}\label{sec:symmetry}
For a real target and real spectral projector, conjugating all jump matrices conjugates the dissipative velocity. Since a Hermitian velocity has real spectral diagonal, the population response is unchanged. At coefficient level the operation is $C_p\mapsto\bar C_p$. If $C_p\succeq0$, both $\bar C_p$ and $\Re C_p=(C_p+\bar C_p)/2$ are PSD, and their traces agree. Imaginary covariance entries can contribute imaginary off-diagonal velocity; they cannot contribute a real energy population.

For a complete stationary generator the corresponding coherent transform is $K\mapsto-\bar K$, because complex conjugation reverses the sign of $i$. One need not preserve this particular transformed control: after averaging, the zero populations suffice to reconstruct an allowed unrestricted global control. This is why feasibility completeness does not extend automatically to a restricted coherent-support class.

Parity is diagonal with signs $\pm1$ in the real word basis. Its average kills only the even--odd covariance blocks. Reflection exchanges the two pairs within each of the outer and inner orbits and reverses the local word factors. Write $S_p$ for this orthogonal word-order permutation. Following real-part and parity averaging, a prototype covariance is the sum of the aligned covariances on its pair orbit. The physical covariance on each pair is half that prototype, with the appropriate $S_p$ conjugation. Consequently normalization remains the sum of prototype traces, and PSD eigenvalues are halved by the physical split.

Mixtures preserve jump locality by concatenating jump lists after multiplying each list by the square root of its mixture weight. No step forms a coherent sum of operators on disjoint supports. Conversely every feasible prototype tuple factors into such local jumps. Distinct Gibbs populations at finite $\beta\ne0$ are needed for the off-diagonal coherent reconstruction. At $\beta=0$, scalar $\rho$ commutes with every $K$ and diagonal-population cancellation is not sufficient; that case is outside all stated parameter boxes.

This is an application of symmetry reduction in semidefinite feasibility~\cite{GP2004}. It preserves existence of stationary controllers with unrestricted coherent control. It does not establish preservation of primitivity under arbitrary averaging, although strict positive prototype covariance supplies a separate sufficient primitivity criterion.

\section{Uniform degree-ten spectral certificate}\label{sec:spectral}
Set $t=\lambda/r_0$, where $r_0=10^{-7}$, and $D=10^{110}$. The certificate contains rational degree-ten polynomials
\[
\widehat U(t)=\sum_{n=0}^{10}U_nt^n/D,\quad
\widehat E(t)=\sum_{n=0}^{10}E_nt^n/D,
\quad \widehat q(t),\widehat p(t),
\]
with all numerators stored as decimal integer strings. Acceptance checks the literal Hamiltonian, dimensions, radius, degree, denominator, and coordinate list.

\subsection{Eigen residuals and actual eigenspaces}
Expand the complete polynomial
\[
\mathcal R(t)=(H_0+r_0tV)\widehat U(t)
-\widehat U(t)\diag\widehat E(t)
\]
through degree 20, and the squared column-norm defects through degree 20. Summing absolute coefficients bounds these on $|t|\le1$. For every column, let $r_e$ bound its residual Euclidean norm by the entrywise one norm, and let $n_e$ bound its squared-norm defect. Exact evaluation gives
\[
r_e<7.726\times10^{-72},\qquad n_e<1.592\times10^{-72}.
\]
The approximate energy intervals remain disjoint, with actual consecutive gaps greater than $g=79/1000$. Normalizing an approximate vector changes its norm by at most the conservative $n_e$ allowance. The spectral theorem locates an actual eigenvalue within $2r_e$ of each approximate energy. The 32 disjoint intervals account for the whole spectrum.

For a normalized approximate vector associated with an isolated eigenvalue, its component orthogonal to that eigenspace is bounded by the residual divided by the separation. After a harmless sign choice, the column discrepancy is at most $n_e+4r_e/g$. Since $\sqrt{32}<6$,
\[
e_E=2r_e<1.546\times10^{-71},\qquad
e_U=6(n_e+4r_e/g)<2.357\times10^{-69}.
\]
No rank cutoff, floating eigensolver acceptance, or assumed exact orthogonality is involved. These bounds also identify continuous ordered projectors over the entire real segment.

\subsection{Normalized Gibbs anchor and transport}
At $\lambda=0,\beta=4$, the verifier evaluates the order-300 Taylor polynomial of $e^{-4H_0}$ with exact integers, normalizes it, and rounds the state entries at scale $10^{90}$. The inherited routine uses $\|4H_0\|<37$, $e^{37}<3^{37}$, and
\[
r_{\exp}=\frac{3^{37}37^{301}}{301!}.
\]
Because $H_0$ is traceless, Jensen's inequality gives $\Tr e^{-4H_0}\ge32$. The normalized state error is bounded by
\[
\delta_0=\frac{2r_{\exp}}{1-r_{\exp}}+16\,10^{-90}<10^{-85}.
\]
Evaluating its diagonal against $\widehat U(0)$ and adding $4e_U+2\delta_0$ gives a rational initial population error $e_0$. The polynomial weights obey $\widehat q(0)=\widehat p(0)$ exactly.

The full residual of
\[
\widehat q_i'(t)+4\widehat E_i'(t)\widehat q_i(t)
\]
is bounded by $d_q<9.669\times10^{-72}$, while the exponent-rate bound is below $1/10$. Variation of constants on either half of $[-1,1]$ costs a factor below two. The actual-versus-polynomial energy error is bounded separately, so
\[
e_q=2e_0+32e_E+2d_q
\]
controls each weight against the appropriately anchored exponential of the actual energy difference. This uses the exact spectral representation of the Gibbs state and does not differentiate a noncommuting matrix exponential as a product.

The polynomial normalization residual is
\[
\left(\sum_i\widehat q_i\right)\widehat p_j-\widehat q_j,
\]
expanded through degree 20. Its coefficient-sum norm is $d_Z<6.146\times10^{-73}$. The polynomial weight sum is greater than $0.9$ and $32e_q<0.1$. Bounding the resulting quotients gives the conservative one-norm estimate
\[
e_p=32(130e_q+2d_Z)<8.056\times10^{-65}.
\]
Indeed, the true weight sum exceeds $0.8$. Since $|\widehat p_i|<2$, the quotient error is at most
\[
\frac{d_Z+65e_q}{0.8}<2d_Z+130e_q.
\]
Here $65e_q=e_q+2(32e_q)$ accounts for one weight and the total normalization error. Summing over 32 populations proves the displayed bound. All quantities are exact fractions before display conversion.

\subsection{Map coefficients and discarded terms}
Using literal signed permutation words, the verifier forms $\widehat U^{\mathsf T}F_a\widehat U$, followed by the population formula in Section~\ref{sec:literal}, retaining degree ten. Integer products precede each nearest-integer rounding. Let
\[
u_n=\max(\|U_n/D\|_1,\|U_n/D\|_\infty),
\qquad v_n=\max_i|(p_n)_i/D|.
\]
The scalar coefficient convolution $128(u*u*u*u*v)$ bounds the untruncated response polynomial. Its tail above degree ten is less than $4.381\times10^{-66}$. The factor 128 safely covers gain/loss, cross-coordinate multiplicity, and the spectral sum.

The verifier checks $\sum u_n<10$, $\sum v_n<2$, and bounded transformed coefficients. Set $\epsilon=11/(2D)$. Each transformed-word polynomial is rounded coefficientwise once, so its coefficient-sum entry error is at most $\epsilon$. Its exact truncated coefficient-sum entry norm is less than $(\sum u_n)^2<100$. The population coefficient norm is below two. The 32 spectral terms, gain/loss, and symmetric-coordinate multiplicity give a factor 128. Rounding both transformed factors therefore changes the response by at most
\[
256(200\epsilon+\epsilon^2)+\frac{11}{2D}
<\frac{3\times10^5}{D}<\frac{10^{10}}{D},
\]
including the final coefficientwise rounding. Truncating intermediate transforms leaves retained coefficients unchanged; all discarded degrees are covered by the separate four-$U$, one-population convolution tail. For the replacement of polynomial eigenspaces and populations by the actual target, note that $e_U<1/4$. An exact transformed word has operator norm one, its polynomial counterpart has norm below two, and their difference is below $3e_U$. Replacing the two word factors costs at most $9e_U$ in either gain or loss; replacing populations costs at most $4e_p$. For the loss, Cauchy--Schwarz controls the transformed-column inner product. For the gain, use the nonnegative actual populations with sum one and the one-norm bound on their error; the polynomial populations need not be positive. Including both terms and the symmetric-coordinate factor at most two gives $36e_U+16e_p<1000(e_U+e_p)$. Combining these errors with the tail and rounding allowances gives
\[
e_A=1000(e_U+e_p)+128\!\sum_{n>10}(u*u*u*u*v)_n+10^{10}/D
<8.057\times10^{-62}.
\]
The literal activity row is exact; treating it with the same error bound is conservative. The saved map polynomial is accepted only if every coefficient equals the reconstructed integer array.

\subsection{Temperature width}
For the normalized Gibbs family, the Duhamel formula and Schatten H\"older inequality give
\[
\|\partial_\beta\rho\|_1\le2\|H_\lambda\|<20.
\]
At fixed $\lambda$ the eigenprojectors do not vary with $\beta$. A symmetric covariance coordinate has dissipative trace-norm bound at most four, hence the map-entry error increases by at most $80|\beta-4|$. All new certificates use $|\beta-4|\le10^{-50}$. This width is independent of the coupling coordinate; it is not a correlated-corner test.

\section{Global full-row-rank certificate}\label{sec:rank}
The rational matrices $N_0,R_0$ in the rank certificate are computed from an unweighted row Gram matrix at zero during discovery. This origin is irrelevant to acceptance. The verifier directly forms every integer coefficient of $N_0\widehat A R_0-I$ with denominator $D^3$, without rounded products. Its coefficient row-sum bound is
\[
\vartheta_{\mathrm{poly}}<0.006860754.
\]
With $\|N_0\|_\infty<1.351\times10^8$ and $\|R_0\|_\infty<3.985$, target uncertainty adds
\[
128\|N_0\|_\infty(e_A+80\,10^{-50})\|R_0\|_\infty
<5.51\times10^{-38}.
\]
Thus $\|N_0 A R_0-I\|_\infty<0.01$ on the whole $[-10^{-7},10^{-7}]\times B$ rectangle. Neumann inversion proves invertibility of this square matrix. Since its image is contained in the image of $N_0$, the square $N_0$ is invertible. Therefore $A R_0(N_0 A R_0)^{-1}N_0=I$, proving row rank 32 and the right-inverse norm bound below $6\times10^8$.

This is rank of the actual population/activity map, not of a covariance-weighted correction Gram matrix. The latter can become badly conditioned when covariances approach a face even though $A$ remains fully regular. The rank certificate uses no positive-controller seed and remains valid across both feasibility-boundary brackets.

\section{Patch acceptance with complete error budgets}\label{sec:patch}
Let a patch have rational endpoints $\ell<u$, center $c=(\ell+u)/2$, radius $h=(u-\ell)/2$, and $\lambda=c+hs$, $|s|\le1$. The quadratic predictor is $\widehat x(s)=\sum_{n=0}^2x_ns^n/D$. Each patch supplies rational $N,R,T_j$, all at denominator $D$. Discovery interpolates previously found covariances, corrects the center, and builds a covariance-adapted metric. Acceptance does not rely on those operations having converged.

\subsection{Exact translation and model errors}
The global map polynomial is translated by the binomial theorem. Each local coefficient is rounded once at denominator $D$, so the uniform additional entry error is bounded by $(q+1)/D$ with $q=10$. Set
\[
\epsilon_A=e_A+(q+1)/D+80\,10^{-50},\quad
n_N=\|N\|_\infty,\quad n_R=\|R\|_\infty,
\quad n_x=\sum_{n=0}^2\|x_n/D\|_1.
\]
Rounded coefficient products give degree-ten $\widehat M$ and degree-twelve $\widehat f$ approximating
\[
M=NAR,\qquad f=N(b-A\widehat x).
\]
The uniform induced-norm error bounds are
\[
e_M=128n_N\epsilon_A n_R+32(q+1)/D,
\qquad e_f=n_N\epsilon_A n_x+(q+3)/D.
\]
The factors 128 and 32 count the actual matrix dimensions. Large metric norms are included explicitly, not discarded as coordinate artifacts.

\subsection{Inverse and correction recurrences}
Writing $\widehat M=\sum M_ns^n$ and $\widehat f=\sum f_ns^n$ in rational units, the verifier starts $J_0=I$, $y_0=f_0$, and generates coefficients through degree 20 by the formal recurrences
\[
J_n=-\sum_{k=1}^{\min(n,q)}M_kJ_{n-k},\qquad
 y_n=f_n-\sum_{k=1}^{\min(n,q)}M_k y_{n-k},
\]
with nearest-integer rounding after each matrix product sum. Missing $f_n$ is zero. These recurrences do not assume $M_0=I$ exactly. The discrepancy and all recurrence roundings are included by checking the complete resulting polynomial products afterward.

For the coefficient-sum norm $\|\cdot\|_*$, define
\[
j_r=\|J\widehat M-I\|_*,\quad j_n=\|J\|_*,\quad
 y_r=\|\widehat M\widehat y-\widehat f\|_*,\quad y_n^*=\|\widehat y\|_*.
\]
The products are expanded through their full degree 30. Then
\[
\theta=j_r+j_ne_M<1/4,
\qquad \|M^{-1}\|_\infty\le \mu:=j_n/(1-\theta).
\]
Indeed $\|JM-I\|<1$ makes $JM$, hence $M$, invertible in the finite square system. The actual solution $y=M^{-1}f$ satisfies
\[
\|y-\widehat y\|_\infty\le e_y:=\mu(y_r+e_M y_n^*+e_f).
\]
The exact physical covariance is defined using $x=\widehat x+Ry$, so $Ax=b$ follows algebraically. The small $e_y$ bounds positivity error; it is not a nonzero stationarity error.

\subsection{Bernstein matrix positivity}
For each block define the degree-20 polynomial
\[
W_j(s)=T_j C_j(\widehat x(s)+R\widehat y(s))T_j^{\mathsf T}
=\sum_{n=0}^{20}W_{j,n}s^n.
\]
For sign $\sigma\in\{-1,1\}$, put $s=\sigma v$, $0\le v\le1$. Its Bernstein coefficients are
\[
B_{j,k,\sigma}=\sum_{n=0}^{k}
\frac{\binom{k}{n}}{\binom{20}{n}}\sigma^n W_{j,n},
\qquad k=0,\ldots,20.
\]
The Bernstein basis $\binom{20}{k}v^k(1-v)^{20-k}$ is nonnegative and sums to one. The verifier uses the least common multiple of the binomial denominators to represent every $B$ exactly. All 168 matrices $B-10^{-4}I$ are proved SPD by Sylvester's criterion. A fraction-free Bareiss recurrence checks symmetry, positivity of each leading determinant pivot, and exact divisibility; there are no floating eigenvalue tests or pivot tolerances.

The transformed correction gain and metric bound are
\[
G=\max_{j,i}\sum_{a=1}^{32}\sum_k
 |(T_j C_j(R_{\cdot a})T_j^{\mathsf T})_{ik}|,
\qquad
\mathcal T=\max_j\|T_j\|_\infty\|T_j^{\mathsf T}\|_\infty.
\]
Hence the true transformed covariance is above $(10^{-4}-Ge_y)I$. Strict positivity of this congruence proves that $T_j$ is nonsingular; invertibility is not assumed from an approximate Cholesky factor. Undoing it and applying the reflection split yields
\[
C_p\succ \frac{10^{-4}-Ge_y}{2\mathcal T}I_{15}.
\]
Acceptance requires $Ge_y<10^{-4}/2$ and the displayed fraction greater than $10^{-33}$ on every patch.

\subsection{Coverage and continuous selection}
The route manifest lists rational endpoints in order. The acceptance program checks that the first is exactly $-2.6\times10^{-8}$, the last exactly $5\times10^{-8}$, every interval has positive length, every neighboring pair shares precisely the same endpoint, and no certificate file is duplicated. Certificate endpoints must agree with manifest endpoints. Thus no uncovered interval can be hidden by plotting or floating rounding.

The exact local formula is continuous wherever $M$ is invertible. At each boundary of two closed patches, the controls need not agree. Full row rank and strict positive covariance permit extending each local feasible solution slightly beyond its certified endpoint. More generally, each point of the compact rectangle admits a continuous strictly positive local solution by a right-inverse correction. Shrink each local neighborhood so that every physical covariance stays strictly above $10^{-33}I$, which is possible by the strict center margin and continuity. A finite open cover and subordinate continuous partition of unity then produce a single continuous feasible covariance selection with that same floor. Positive matrix square roots give continuous local jump factors. The canonical projector formula
\[
K_c=i\sum_{i\ne j}\frac{P_i\D_C(\rho)P_j}{p_i-p_j}
\]
is continuous and avoids eigenvector-sign choices. This proves existence of a continuous controller family without asserting that the raw patch predictors themselves match.

\section{Inherited endpoint obstructions and resources}\label{sec:endpoints}
The positive and negative endpoint boxes retain radius $10^{-40}$ in each parameter. The covariance/controller arrays for the two positive certificates and the polynomial witness coefficients for the two negative certificates have denominator $10^{110}$. The current fresh replay checks all four and produces 96 successful checks. This inherited result is needed only to bound the origin component from outside and to retain the stronger endpoint covariance margins.

\subsection{Actual target at each box center}
For rational center $a/b$, write $B=bH_0+aV$. An exact order-300 Taylor polynomial of $e^{-4B/b}$ is normalized and rounded at scale $10^{100}$. With the same exponential remainder as in Section~\ref{sec:spectral},
\[
\delta_\rho=\frac{2r_{\exp}}{1-r_{\exp}}+16\,10^{-100}<10^{-95}.
\]
Rational eigenvectors are bound to the literal $B$ by integer residuals and norm-defect checks. Thirty-two separated residual intervals exhaust the spectrum and imply a uniform gap above $0.079$. The actual map is rebuilt from those enclosures and the literal local basis; a roundoff-sized spectral residual is never treated as exact stationarity.

\subsection{Positive boxes}
At $-2.6\times10^{-8}$ and $5\times10^{-8}$, the supplied rational seed $x_0$, correction matrices $N,R$, and congruences $T_j$ define the actual solution by $x=x_0+R(NAR)^{-1}N(b-Ax_0)$. Uniform Neumann and congruence tests prove physical covariance floors above $6.0424\times10^{-26}$ and $5.2215\times10^{-25}$ respectively, hence the advertised common $10^{-27}$ floor. Parameter transport uses conservative map derivatives of 2000 in $\lambda$ and 80 in $\beta$. These isolated-box derivative estimates are not used to justify the new long connected route.

\subsection{Exactly commuting negative witnesses}
At $b_+=6\times10^{-8}$ and $b_-=-3\times10^{-8}$, define the literal rational matrix polynomial
\[
W=p(H_{b_\pm}/10),\qquad \deg p\le31.
\]
Integer multiplication verifies $W=W^{\mathsf T}$ and $[W,H]=0$, and squared rational entries prove $\|W\|_F<2$. This exact commutation is essential when coherent amplitudes are unrestricted.

For every physical pair, assemble the full 15-dimensional complex-noise response
\[
(Q_p)_{ab}=\Tr W\left(F_{p,b}\rho F_{p,a}^\dagger-
\tfrac12\{F_{p,a}^\dagger F_{p,b},\rho\}\right).
\]
A coefficient vector $c$ gives $\Tr W\D_L(\rho)=c^\dagger Q_pc$. The real-gauge arrays are checked symmetric and are unitarily equivalent to the Hermitian Pauli-gauge response. All directions, including cross-parity directions and complex coefficients, are covered. Rational congruences prove
\[
Q_p(\widetilde\rho)-2\times10^{-28}I\succ0
\]
for all four physical pairs at each center.

For $\|c\|_2=1$, the local word basis gives $\|L\|\le\sqrt{15}$ and $\|\D_L(X)\|_F\le30\|X\|_F$. The state-replacement error in the response is less than $360\delta_\rho$. To move away from the center, keep the exact spectral weights $w_i$ but transport the actual projectors:
\[
W(\lambda)=\sum_iw_iP_i(\lambda).
\]
This commutes exactly with each actual Gibbs state and keeps Frobenius norm below two. Differentiating ordered projectors in the gapped region gives $\|W'\|_F<16/g$. The normalized Duhamel formula gives $\|\partial_\lambda\rho\|_1\le40$ and $\|\partial_\beta\rho\|_1\le20$. The total response loss is bounded by
\[
(960/g+2400)|\lambda-b_\pm|+1200|\beta-4|<1.576\times10^{-36}.
\]
Subtracting this and the state error leaves a response floor greater than $10^{-28}$. The coherent trace contribution vanishes exactly. Summation over jumps and Cauchy--Schwarz yield $\|\LL(\rho)\|_F\ge10^{-29}S$. Freezing a noncommuting approximate witness would not suffice; that is not the construction used here.

\subsection{Bounded control at semidefinite endpoints}
The proof of the $3200$ coherent norm bound uses only PSD covariance, unit activity, zero populations, $\|H\|<10$, $g>0.079$, and $\beta>3.99$. It therefore continues to a normalized feasible boundary covariance even when strict positivity is lost. It does not divide a global residual by the smallest Gibbs probability gap. This observation rules out obligatory divergence of the canonical coherent control; it supplies no boundary primitivity or rate assertion.

\section{Component topology and common kernels}\label{sec:boundary}
The normalized full covariance set is a compact product-cone slice. The zero-population condition is continuous in $(\lambda,C)$ on the simple-spectrum segment. Its zero set is compact and its parameter projection is closed. The spectral criterion at $\beta=4$ identifies that projection with stationary feasibility. No compactness assumption on the arbitrary Hamiltonian variable is needed.

The component containing zero is an interval, because it is a connected subset of the real line. It is closed as a component of a compact set. The connected positive route puts $[-2.6\times10^{-8},5\times10^{-8}]$ inside it. Strict positivity and full row rank extend feasibility locally past both ends, while the open negative neighborhoods at $-3\times10^{-8}$ and $6\times10^{-8}$ keep the component endpoints strictly inside the stated brackets. This does not classify other components. In particular, a component endpoint need not have a whole one-sided interval of infeasibility if other components accumulate nearby.

At a feasible interior boundary point, a strictly positive tuple would extend by a local right-inverse correction. Thus the feasible fiber contains no interior point of the product PSD cone. The finite-dimensional common-kernel argument in the main text upgrades this to a fixed nonzero common kernel in some block. It does not require a numerical estimate of an endpoint or a numerically guessed exposing vector.

For PSD matrices $C_r$ and positive weights $w_r$,
\[
\ker\Bigl(\sum_rw_rC_r\Bigr)=\bigcap_r\ker C_r.
\]
Indeed the quadratic forms are nonnegative; their sum vanishes exactly when every one vanishes. PSD then converts a zero quadratic form into a kernel vector. A finite average of feasible tuples remains feasible by linearity and trace normalization. These facts establish the common-face conclusion without introducing a new general facial-reduction method~\cite{BW1981}.

To pull the face back to original complex covariances, lift a real definite-parity common vector into the full 15-word pair basis. The prototype's zero quadratic value is a sum of nonnegative values from the original covariance on a pair and the aligned covariance on its reflected partner; real-part and parity averages add only nonnegative terms. Each value is zero, hence both original covariances annihilate the corresponding vector. The pair orbit and vector may depend on the endpoint, but the conclusion holds for every original feasible representation at that endpoint. It proves neither a common rank for all controllers nor singularity of every physical pair.

\section{Reproduction and evidence roles}\label{sec:reproduction}
The compact archive separates immutable rational input data, acceptance programs, discovery helpers, diagnostic scripts, and formal proofs. Run the supplied top-level reproduction script from the unpacked archive. The exact continuation entry point reconstructs the global map, verifies its identity against the stored coefficient array, recomputes the global error bound, checks rank, and checks all route patches. Saved result JSON is output, not an acceptance premise. The endpoint replay is separate and uses the preserved DRE10 checker.

The route consists of \PatchCount{} accepted patches and \RouteChecks{} exact checks. Every patch has 168 Bernstein positivity tests plus dimension, domain, inverse, error, and physical-floor tests. The program checks the full rational coverage chain. Deliberate invalid mutations include zero correction matrices, zero covariance congruences, missing predictor coefficients, wrong denominators, reversed/out-of-domain intervals, incorrect recurrence degree, wrong rank-inverse sign, missing endpoints, and an interior coverage gap. Valid paired sign reversals and congruence sign reversals are accepted. The mutation checks test intended failure modes, not all possible implementation errors.

A separate complex-Pauli high-precision diagnostic rebuilds the actual spectrum and Gibbs populations, solves the actual correction equation, factors covariances, assembles the full-spin dissipator, and checks coherent cancellation at representative parameters. It does not import the exact verifier's state Taylor expansion or spectral vectors. These are numerical consistency tests; they do not replace the uniform exact certificate.

The input provenance ledger records SHA256 hashes for the complete historical delivery, the previous manuscript, and the DRE10 packet. These original archives are preserved unchanged and are not repeatedly embedded in the new compact package. The new package retains the minimal exact dependencies and source rights needed for reproduction. Rejected discovery candidates and temporary renders are not accepted scientific evidence; any omitted regenerable outputs are listed with regeneration instructions.

\section{Scoped Lean supplement}\label{sec:lean}
The new supplement contains \FormalCount{} compiled theorems in \FormalModules{} source module, using real linear maps, topological modules, and symmetric bilinear forms. It is substantive algebraic support, not a formalization of the physical parameter rectangle. The exact declaration inventory and assumptions accompany the sources. Four false negative controls must fail with mathematical goals, not syntax errors.

\subsection{Correction and affine constraints}
The correction theorem proves $A(x+R(b-Ax))=b$ from a genuine right-inverse identity. A compressed right inverse implies surjectivity. A linear-equivalence version proves recentering with the actual compressed map. Finite normalized affine mixtures preserve $Ax=b$. These statements do not prove the existence of an inverse from the numerical Neumann bound or identify $A$ with the physical population map.

\subsection{PSD forms and kernel intersection}
For a real symmetric PSD bilinear form, the development proves that a zero quadratic value is equivalent to annihilation of every vector. The proof uses nonnegativity on $x+ty$ and the quadratic discriminant. Nonnegative finite mixtures preserve PSD, and strictly positive weighted mixtures have the intersection of the constituent radicals. Pullbacks and their averages preserve PSD. Combined feasible-mixture theorems preserve both the affine equation and PSD.

The common-face theorem takes an explicit common zero-quadratic witness as input. It does not construct that witness from a physical boundary. A separate properness theorem excludes a PSD witness with strictly positive quadratic value from the zero set, rather than claiming to formalize the whole general theory of exposed faces.

\subsection{Symmetry, continuity, and numerical interfaces}
Normalized symmetry averages preserve constraints when the transformations preserve them. Averaging an involution with identity gives a fixed point and retracts invariant vectors. Finite continuous weights and predictors give a continuous weighted sum; existence of a subordinate partition of unity is not formalized here.

Scalar residual-radius and positive-margin lemmas support the error-budget logic. A weighted lower-bound lemma is the algebra used after Bernstein positivity and normalization have been established, not a proof of Bernstein conversion or basis properties. A boundary-logic lemma takes an explicit stability implication and a non-interiority predicate; it does not hide an unproved openness theorem inside a definition.

\subsection{Audit and exclusions}
The build audits every declaration's axioms and rejects unfinished proofs, user axioms, and native decision shortcuts. Only standard Lean foundations are reported. The false controls reverse the correction sign, remove affine normalization, remove PSD positivity, or allow a zero mixture weight in a kernel-intersection inference.

The physical real/complex covariance identification, literal Pauli map, Gibbs enclosure, exact integer arrays, matrix pivot criterion, operator Neumann inversion, parameter openness, common-witness existence, positive square roots, and full-spin attraction remain analytic or exact-Python evidence. The 13 inherited declarations in four modules were copied byte-identically and freshly compiled; these concrete matrix and scalar results are inventoried separately; their presence is not counted as new DRE11 science. Neither the new nor inherited formal material closes the entire physical proof in the Lean kernel.

\section{Limitations and next questions}
The origin component is now connected to both inner positive boxes, and population-map rank loss is excluded across the boundary brackets. The remaining structural questions are the actual endpoint values, their common face dimensions and exposing directions, boundary primitivity, and any other feasible components. Improving experimental tolerances or deriving a mixing rate requires different quantitative work. The very small coupling and temperature scales are not presented as useful hardware tolerances. A coherent Hamiltonian restricted to four-site support is not certified here.

The paper claims a concrete finite-system advance using established methods. It makes no exhaustive priority claim about local Gibbs preparation, semidefinite continuation, symmetry reduction, or facial geometry. The separate internal reviews and exact checks reduce error risk but are not external peer review.

\bibliographystyle{plainnat}
\bibliography{references}